\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The number of reachable chip configurations is eventually a quasipolynomial}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\file}[1]{\texttt{#1}}

\title[Reachable chip configurations]{The number of reachable chip configurations is eventually a quasipolynomial}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Put $c$ chips on one vertex of a finite connected graph $G$ with $n$ vertices. A vertex that has at least as many
chips as its degree may fire, that is, send one chip along each of its edges. Let $R(c)$ be the number of
configurations that can be reached in this way. Schneider conjectured in 2011 that for large $c$ the number $R(c)$ is
given by a quasipolynomial in $c$ of degree $n-1$. We prove this, also for graphs with parallel edges. The leading
coefficient is $1/((n-1)!\,\kappa(G))$, where $\kappa(G)$ is the number of spanning trees, and for simple graphs the
second coefficient is constant too. The proof is short: a certificate of Hujter, Kiss and T\'othm\'er\'esz for
unreachable configurations turns reachability into a formula of Presburger arithmetic, and sets defined by such
formulas have simple counting series. The main step, that the reachable configurations form a semilinear set, also
follows from older theorems of M\"uller and Mayr on persistent vector replacement systems. For paths on which the
chips start next to an end we find the exact point from which on $R(c)$ is given by the quasipolynomial. It is
quadratic in $n$, much larger than suggested in 2011.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The game}

Let $G$ be a finite connected graph with vertex set $V$. Parallel edges are allowed, loops are not. We write $n$ for the
number of vertices, $E$ for the number of edges, $a(v,w)$ for the number of edges between $v$ and $w$, and
$d(v)=\sum_wa(v,w)$ for the degree of $v$. A \emph{configuration} is a vector $s\in\NN^V$, where $\NN=\{0,1,2,\dots\}$. We
think of $s(v)$ chips on the vertex $v$. A vertex $v$ with $s(v)\ge d(v)$ may \emph{fire}: it sends one chip along each of
its edges. So $v$ loses $d(v)$ chips, and every other vertex $w$ gets $a(v,w)$ chips. A configuration $t$ is
\emph{reachable} from $s$ if a finite sequence of such moves, possibly the empty one, leads from $s$ to $t$.

We fix a vertex $r$ and write $e_v$ for the configuration with a single chip, on the vertex $v$. Let $R(c)$ be the number
of configurations that are reachable from $ce_r$, that is, from $c$ chips on $r$. It is finite, because firing does not
change the number of chips.

For example, let $G$ be the triangle, and let $r$ be its first vertex. From $(4,0,0)$ one gets to $(2,1,1)$, then to
$(0,2,2)$, then to $(1,0,3)$ or $(1,3,0)$, and from both of these back to $(2,1,1)$. There are no other moves, so $R(4)=5$.
For $c=0,1,\dots,9$ the numbers $R(c)$ are $1,1,2,2,5,7,8,12,15,17$, see sequence A188623 in \cite{OEIS}. Schneider
\cite[Theorem 3.3]{Sch} proved that for all $c\ge1$, but not for $c=0$,
\begin{equation}\label{eq:triangle}
  R(c)=\tfrac16(c^2+3c-6)\ \text{ if $3$ divides $c$},\qquad R(c)=\tfrac16(c^2+3c+2)\ \text{ otherwise}.
\end{equation}

A function $q:\ZZ\to\ZZ$ is a \emph{quasipolynomial} if there is an integer $p\ge1$ such that $q$ is given by a polynomial
with rational coefficients on every residue class modulo $p$. Then $q(c)=q_k(c)c^k+\dots+q_1(c)c+q_0(c)$, where the
coefficients $q_i$ are functions of $c$ with period $p$. The degree of $q$ is the largest $i$ for which $q_i$ is not zero
everywhere, and the period of $q$ is the smallest possible $p$.

\begin{conjecture}[Schneider {\cite[Conjecture 7.1]{Sch}}]\label{conj}
If $G$ is simple, then there is a quasipolynomial $q$ of degree $n-1$ such that $R(c)=q(c)$ for all sufficiently large
$c$.
\end{conjecture}

\subsection{The result}

Let $\kappa(G)$ be the number of spanning trees of $G$.

\begin{theorem}\label{thm:main}
Let $G$ be a finite connected graph with $n$ vertices, in which parallel edges are allowed, and let $r$ be a vertex of
$G$. Then there are a quasipolynomial $q$ of degree $n-1$ and a number $c_0$ such that $R(c)=q(c)$ for all integers
$c\ge c_0$. The coefficient of $c^{n-1}$ in $q$ is the constant $1/((n-1)!\,\kappa(G))$.
\end{theorem}

In particular, Conjecture~\ref{conj} is true. If $G$ is simple and $n\ge3$, then the coefficient of $c^{n-2}$ is constant as
well, see Section~\ref{sec:leading}. In \cite[Section 8]{Sch} it is suggested that $c_0=2E-n$ should be large enough. This is
not so: for the path with $n\ge4$ vertices and $r$ next to an end the smallest possible $c_0$ is $(n-1)(n-2)/2$, while
$2E-n=n-2$ (Proposition~\ref{prop:path}).

\subsection{What was known, and what is new}

Schneider proved the conjecture for the triangle and tested it by computer for a few other graphs. The paper \cite{Sch} also
shows for every simple graph that $R(c)$ is asymptotically equal to $c^{n-1}/((n-1)!\,\kappa(G))$ \cite[Theorem 6.1]{Sch},
and that one gets a quasipolynomial if numbers of chips may be negative on the way \cite[Theorem 4.1]{Sch}. What was missing
is the existence of $q$.

This step is not new as a method. Let us add one more move to the game, which is always possible and puts an additional chip
on $r$. This gives a vector replacement system, or in other words a Petri net with weighted arcs, see also \cite[Section 1]{HKT}.
It is \emph{persistent}: a possible move stays possible when a different move is made first, because only the firing of $v$ takes
chips away from $v$. M\"uller \cite{Mue} and Mayr \cite{Mayr} proved that the set of all states that a persistent system can reach
is semilinear, that is, a finite union of sets of the form \eqref{eq:linear} below. Landweber and Robertson \cite{LR} had proved
this before for nets in which a move takes at most one token from every place. Since more chips never prevent a move, all chips
can be added at the beginning. So the states that can be reached from the empty configuration are the configurations $t$ that are
reachable from $ce_r$, where $c$ is the number of chips of $t$. Counting this semilinear set by the number of chips gives a
quasipolynomial for large $c$, as in Section~\ref{sec:series}. We have not found this consequence in the literature on
chip-firing.

The proof given here is short and direct, and it does not use the theory of these systems. A certificate of Hujter, Kiss and
T\'othm\'er\'esz \cite{HKT} for unreachable configurations turns reachability into an explicit formula of Presburger
arithmetic. The certificate also gives us the leading coefficients and the result about paths.

\section{Configurations that cannot be reached}\label{sec:cert}

For $x\in\ZZ^V$ let $Lx$ be the vector with the entries $(Lx)(v)=d(v)x(v)-\sum_wa(v,w)x(w)$. If every vertex $v$ fires $x(v)$
times, then $s$ becomes $s-Lx$. Since $G$ is connected, $Lx=0$ if and only if $x$ is constant. We write $y\le x$ if
$y(v)\le x(v)$ for all $v$. A vector $x\in\NN^V$ is called \emph{legal} from a configuration $s$ if there is a sequence of
moves, starting from $s$, in which every vertex $v$ fires exactly $x(v)$ times.

\begin{lemma}[Hujter, Kiss and T\'othm\'er\'esz]\label{lem:cert}
Let $s$ be a configuration and $x\in\NN^V$. Then $x$ is legal from $s$ if and only if for every $y\in\NN^V$ with $y\le x$ and
$y\ne x$ there is a vertex $v$ with $y(v)<x(v)$ and $(s-Ly)(v)\ge d(v)$.
\end{lemma}

This is the certificate in the proof of \cite[Theorem 12]{HKT}, which is about directed graphs. The argument goes back to
Bj\"orner and Lov\'asz \cite[Lemma 1.4]{BL}, see also \cite[Theorem 7.2]{Sch}. We repeat the proof.

\begin{proof}
Suppose that the condition holds. We start with $y=0$. As long as $y\ne x$, there is a $v$ with $y(v)<x(v)$ that may fire in the
present configuration $s-Ly$. We let it fire and replace $y$ by $y+e_v\le x$. After finitely many moves $y=x$. So $x$ is legal.

Now let $x$ be legal, and let $v_1,\dots,v_m$ be the vertices that fire, in this order. Let $y\le x$ and $y\ne x$. Since every
vertex $v$ occurs $x(v)$ times in the sequence, there is a smallest $i$ such that $v_i$ occurs more than $y(v_i)$ times among
$v_1,\dots,v_i$. Let $v=v_i$, and let $z(w)$ be the number of times that a vertex $w$ occurs among $v_1,\dots,v_{i-1}$. By the
choice of $i$ we have $z\le y$ and $z(v)=y(v)$. Moreover $y(v)<x(v)$, because $v$ occurs at least $y(v)+1$ times. Since $v$ can
fire after the first $i-1$ moves, $(s-Lz)(v)\ge d(v)$. The vector $u=y-z$ has no negative entries, and $u(v)=0$. So
$(Lu)(v)=-\sum_wa(v,w)u(w)\le0$, and $(s-Ly)(v)=(s-Lz)(v)-(Lu)(v)\ge d(v)$.
\end{proof}

A configuration $t$ is called \emph{debt-reachable} from $s$ if $t=s-Lx$ for some $x\in\ZZ^V$. Since we can add a constant to
all entries of $x$, there is exactly one such $x$ whose smallest entry is $0$, the \emph{reduced firing vector}. Every
reachable configuration is debt-reachable.

\begin{lemma}\label{lem:obstruction}
Let $t$ be debt-reachable from $s$, with the reduced firing vector $x$.
\begin{enumerate}
\item[(a)] The configuration $t$ is not reachable from $s$ if and only if there is a vector $z\in\NN^V$ with $z\ne0$, $z\le x$
and
\begin{equation}\label{eq:obstruction}
  t(v)+(Lz)(v)\le d(v)-1\qquad\text{for all $v$ with $z(v)>0$.}
\end{equation}
\item[(b)] If $t$ is not reachable from $s$, then there is a set $S\subset V$ with $2\le|S|\le n-1$ that induces a connected
subgraph of $G$ and contains at most $2e(S)-|S|$ chips of $t$, and $x(v)\ge1$ for all $v\in S$. Here $e(S)$ is the number of
edges with both ends in $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $y=x-z$, then $s-Ly=t+Lz$. So Lemma~\ref{lem:cert} says that $x$ is legal if and only if there is no such $z$. If $x$
is legal, then $t$ is reachable. Conversely, let $t$ be reachable. Then $t=s-Lx'$ for a legal vector $x'$, and $x'\ge x$
because $x'-x$ is constant and $x$ has an entry $0$. If there were a $z$ as in (a), then $z\le x'$, and in the same way $x'$
would not be legal.

(b) Let $z$ be as in (a), and let $S$ be the vertex set of a connected component of the subgraph that is induced by the vertices
$v$ with $z(v)>0$. Then $x(v)\ge z(v)\ge1$ for $v\in S$, and $S\ne V$ because $x$ has an entry $0$. We add up the numbers
$(Lz)(v)$ for $v\in S$. An edge with both ends in $S$ contributes $0$ to the sum. An edge from $v\in S$ to a vertex $w\notin S$
contributes $z(v)-z(w)=z(v)\ge1$, and there are $\sum_{v\in S}d(v)-2e(S)$ such edges. So \eqref{eq:obstruction} gives
\[
  \sum_{v\in S}t(v)\le\sum_{v\in S}(d(v)-1)-\Bigl(\sum_{v\in S}d(v)-2e(S)\Bigr)=2e(S)-|S|.
\]
If $S$ had only one element, the right side would be $-1$. So $|S|\ge2$.
\end{proof}

If $t(v)\ge d(v)$ for all $v$, then there is no such set $S$, because every nonempty set $S$ contains at least
$\sum_{v\in S}d(v)\ge2e(S)$ chips. So in this case $t$ is reachable from $s$. This is a lemma of Schneider
\cite[Lemma 6.2]{Sch}, and also a special case of \cite[Theorem 14]{HKT}. For trees the bound $2e(S)-|S|=|S|-2$ in (b) also
follows from \cite[Theorem 14]{HKT} and a theorem of Lyons and Olsen \cite[Theorem 4.1]{LO}.

\section{Proof of the theorem}

\subsection{Reachability as a formula}\label{sec:formula}

Let $A$ be the set of all pairs $(c,t)\in\NN\times\NN^V$ such that $t$ is reachable from $ce_r$. By Lemma~\ref{lem:cert} a pair
$(c,t)$ belongs to $A$ if and only if there is an $x\in\NN^V$ with $t=ce_r-Lx$ such that for every $y\in\NN^V$ with $y\le x$ and
$y\ne x$ there is a $v\in V$ with $y(v)<x(v)$ and $(ce_r-Ly)(v)\ge d(v)$. The graph is fixed. So if we write out the conditions
for all vertices, this is a formula with finitely many variables for natural numbers, namely $c$ and the entries of $t$, $x$ and
$y$. It consists of linear equations and inequalities with integer coefficients, which are combined by \emph{and}, \emph{or},
\emph{not} and by quantifiers over the entries of $x$ and $y$. These are the formulas of \emph{Presburger arithmetic}. Ginsburg
and Spanier \cite[Theorem 1.3]{GS} proved that they define exactly the \emph{semilinear} sets, that is, the finite unions of sets
of the form
\begin{equation}\label{eq:linear}
  b_0+\NN b_1+\dots+\NN b_k=\{b_0+j_1b_1+\dots+j_kb_k:j_1,\dots,j_k\in\NN\},
\end{equation}
where $k\ge0$ and the entries of the vectors $b_0,\dots,b_k$ are natural numbers. So $A$ is semilinear. By a theorem of
Eilenberg and Sch\"utzenberger \cite{ES} and of Ito \cite[Theorem 2]{Ito} every semilinear set is a union of finitely many
\emph{disjoint} sets \eqref{eq:linear} in which $b_1,\dots,b_k$ are linearly independent. We fix such a representation of $A$.
Then every element of $A$ lies in exactly one of these sets, and there it belongs to exactly one choice of $j_1,\dots,j_k$. For
example, if $G$ has two vertices $r$ and $w$ that are joined by $m$ edges, then $A=\NN(1,e_r)+\NN(m,me_w)$.

\subsection{The counting series}\label{sec:series}

Let $|t|=\sum_vt(v)$ be the number of chips of a configuration $t$. Since firing does not change it, $|t|=c$ for all
$(c,t)\in A$. Take one of the sets \eqref{eq:linear} in the representation of $A$ and write $b_i=(g_i,u_i)$ with $g_i\in\NN$
and $u_i\in\NN^V$. For $1\le i\le k$ both $b_0$ and $b_0+b_i$ are in $A$. So $|u_0|=g_0$ and $|u_0+u_i|=g_0+g_i$, and hence
$|u_i|=g_i$. Since $b_1,\dots,b_k$ are linearly independent, $b_i\ne0$, and so $g_i\ge1$. The number of elements of the set with
first entry $c$ is the number of solutions of
$g_0+j_1g_1+\dots+j_kg_k=c$ with $j_1,\dots,j_k\in\NN$. Therefore
\begin{equation}\label{eq:series}
  \sum_{c\ge0}R(c)X^c=\sum\frac{X^{g_0}}{(1-X^{g_1})\cdots(1-X^{g_k})}
\end{equation}
as formal power series in $X$, where the sum on the right runs over the finitely many sets in the representation of $A$.

Let $p$ be a common multiple of all exponents $g_1,\dots,g_k$ that occur for these sets, and let $K$ be the largest $k$. Each
of the polynomials $1-X^{g_i}$ divides $1-X^p$. So the right side of \eqref{eq:series} is $F(X)/(1-X^p)^K$ with a polynomial
$F(X)=\sum_if_iX^i$ with integer coefficients. We have $K\ge1$, because $R(c)\ge1$ for all $c$. The coefficient of $X^{pj}$ in
$1/(1-X^p)^K$ is $\binom{j+K-1}{K-1}$. Hence for all $c\ge\deg F$
\begin{equation}\label{eq:quasi}
  R(c)=\sum_if_i\binom{\frac{c-i}p+K-1}{K-1},
\end{equation}
where $i$ runs through the numbers from $0$ to $\deg F$ that are congruent to $c$ modulo $p$. On every residue class modulo $p$
the right side is a polynomial in $c$ with rational coefficients, and it is an integer for every $c\in\ZZ$. So it defines a
quasipolynomial $q$, and $R(c)=q(c)$ for all $c\ge\deg F$. A much more general theorem on such counting functions is due to Woods
\cite[Theorem 1.10]{Woods}.

\subsection{The leading coefficients}\label{sec:leading}

The degree and the leading coefficient have a geometric reason. The configurations with $c$ chips are the integer points of a
simplex. For large $c$ they fall into $\kappa(G)$ classes of configurations that are debt-reachable from each other, and every
class belongs to a translate of the same lattice. So a large simplex contains about the same number of points of each class. By
Lemma~\ref{lem:obstruction}(b) an unreachable configuration in the class of $ce_r$ has few chips on some set $S$, and so it lies
close to the boundary of the simplex.

\begin{proposition}\label{prop:leading}
For $c\to\infty$ we have $R(c)=\frac1{\kappa(G)}\binom{c+n-1}{n-1}+O(c^{n-2})$. If $G$ is simple and $n\ge3$, then the error term is
even $O(c^{n-3})$.
\end{proposition}

\begin{proof}
For $n=1$ both sides are $1$. Let $n\ge2$, and let $D(c)$ be the number of configurations that are debt-reachable from $ce_r$.
By Lemma~\ref{lem:obstruction}(b) each of them that is not reachable has two vertices with fewer than $2E$ chips. For $n=2$
there are none, because there is no set $S$. For $n\ge3$ there are at most $\binom n2(2E)^2(c+1)^{n-3}$ configurations with $c$
chips and this property. So it is enough to prove both statements for $D(c)$ in place of $R(c)$.

Let $M$ be the group of all $x\in\ZZ^V$ with $\sum_vx(v)=0$, and let $\Lambda\subset M$ be the group of all vectors $Lx$ with
$x\in\ZZ^V$. By the matrix tree theorem $M/\Lambda$, the \emph{critical group} of $G$, has $\kappa(G)$ elements, see the proof of
\cite[Theorem 4.3]{Sch}. Hence there are exactly $\kappa(G)$ homomorphisms $\chi$ from $\ZZ^V$ to the multiplicative group of the
complex numbers with $\chi(e_r)=1$ and $\chi(x)=1$ for all $x\in\Lambda$. If
$|t|=c$, then $\sum_\chi\chi(t)$ is $\kappa(G)$ for $t\in ce_r+\Lambda$ and $0$ otherwise. Therefore
\begin{equation}\label{eq:chi}
  \sum_{c\ge0}D(c)X^c=\frac1{\kappa(G)}\sum_\chi\sum_{t\in\NN^V}\chi(t)X^{|t|}
  =\frac1{\kappa(G)}\sum_\chi\prod_{v\in V}\frac1{1-\chi(e_v)X}.
\end{equation}
The numbers $\chi(e_v)$ are roots of unity. If $\chi$ is trivial, the coefficient of $X^c$ in the product is
$\binom{c+n-1}{n-1}$. In general it is $O(c^{k-1})$ if no number occurs more than $k$ times among the $n$ numbers $\chi(e_v)$. If
they are all equal, they are equal to $\chi(e_r)=1$, and $\chi$ is trivial. So for all other $\chi$ we can take $k=n-1$. This
proves the first statement.

Now let $G$ be simple and $n\ge3$. Suppose that $\chi(e_v)$ is the same number $\omega$ for all vertices $v$ except possibly one
vertex $w$. Let $v$ be a neighbor of $w$. One edge joins $v$ to $w$, and $d(v)-1$ edges join $v$ to other vertices. So
$1=\chi(Le_v)=\omega^{d(v)}/(\omega^{d(v)-1}\chi(e_w))$. Hence $\chi(e_w)=\omega$, and $\chi$ is trivial. So for all other $\chi$
we can take $k=n-2$. This proves the second statement.
\end{proof}

By the proposition $R(c)/c^{n-1}$ converges to $1/((n-1)!\,\kappa(G))$, which is \cite[Theorem 6.1]{Sch} for simple graphs. On
every residue class modulo $p$ the function $q$ is a polynomial in $c$ with this property. So this polynomial has the degree
$n-1$ and the leading coefficient $1/((n-1)!\,\kappa(G))$. This completes the proof of Theorem~\ref{thm:main}.

If $G$ is simple and $n\ge3$, we see in the same way that the coefficient of $c^{n-2}$ in $q$ is the constant
$(1+2+\dots+(n-1))/((n-1)!\,\kappa(G))=n/(2\,(n-2)!\,\kappa(G))$. With parallel edges it need not be constant. For two vertices
that are joined by $m$ edges $R(c)=\lfloor c/m\rfloor+1$.

The proof of Theorem~\ref{thm:main} is constructive. Since Presburger arithmetic is decidable \cite[Theorem 1.2]{GS}, a
representation of $A$ as above can be found by a search, and it gives $q$ and a possible $c_0$. Sections~\ref{sec:formula}
and~\ref{sec:series} use only Lemma~\ref{lem:cert} and the fact that firing does not change the number of chips. Both hold for
directed graphs, where $v$ may fire if it has at least as many chips as outgoing edges and then sends one chip along each of
these. So there $R(c)$ is a quasipolynomial for large $c$ as well, but its degree can be smaller than $n-1$.

\section{The threshold for paths}\label{sec:path}

\begin{proposition}\label{prop:path}
Let $G$ be the path with the vertices $1,2,\dots,n$ in this order, where $n\ge4$, and let $r=2$. Then $R(c)=q(c)$ for all
$c\ge(n-1)(n-2)/2$, but not for $c=(n-1)(n-2)/2-1$.
\end{proposition}

\begin{proof}
Since $\kappa(G)=1$, all configurations $t=(t_1,\dots,t_n)$ with $c$ chips are debt-reachable from $ce_2$. Let
$B=\sum_{k=3}^n(k-2)t_k$ and $m=\max(t_1,B)$. The reduced firing vector $x$ is given by
\begin{equation}\label{eq:pathvector}
  x(1)=m-t_1,\qquad x(j)=m-B+\sum_{k>j}(k-j)t_k\quad(2\le j\le n).
\end{equation}
We call $\{i,i+1,\dots,j\}$ with $i<j$ a \emph{gap} of $t$ if $t_i=t_j=0$ and $t_k=1$ for $i<k<j$. We claim that $t$ is not
reachable if and only if it has a gap $\{i,\dots,j\}$ with $t_1>B$ or with a chip beyond it, that is, with $t_k>0$ for some $k>j$.

First let $t$ be not reachable. The set $S$ in Lemma~\ref{lem:obstruction}(b) is an interval with at most $|S|-2$ chips. It
contains a gap $\{i,\dots,j\}$, because otherwise there would be a vertex with two or more chips between any two successive empty
vertices of $S$, and $S$ would contain at least $|S|-1$ chips. Since $x(j)\ge1$, \eqref{eq:pathvector} gives $t_1>B$ or a chip
beyond the gap. Conversely, let $\{i,\dots,j\}$ be a gap as in the claim. Then $x(2)\ge\dots\ge x(j)\ge1$ by
\eqref{eq:pathvector}. If $i=1$, then $t_1=0$, so there is a chip beyond the gap, and $x(1)=m=B\ge1$. So the vector $z$ with the
entries $1$ on the gap and $0$ elsewhere satisfies $z\le x$. It satisfies \eqref{eq:obstruction}, because $(Lz)(k)=0$ for
$i<k<j$ and $(Lz)(k)=d(k)-1$ for $k=i$ and $k=j$. This proves the claim.

Let $U_1$ be the set of all $t$ that have a gap with a chip beyond it, and let $U_2$ be the set of all other configurations that
are not reachable. Then
\begin{equation}\label{eq:pathseries}
  \sum_{c\ge0}R(c)X^c=\frac1{(1-X)^n}-\sum_{t\in U_1}X^{|t|}-\sum_{t\in U_2}X^{|t|}.
\end{equation}
Let $h=(n-1)(n-2)/2-1$. We show that this is a rational function of degree $h$, where the degree means the degree of the numerator
minus the degree of the denominator. Then it is a polynomial of degree $h$ plus a rational function of negative degree whose poles
are roots of unity. The coefficients of the latter are given by a quasipolynomial for all $c\ge0$. So $R(c)=q(c)$ for all $c>h$,
and $R(h)\ne q(h)$.

We say that a number has the type $0$, $1$ or $2$ if it is $0$, $1$ or at least $2$. For $t\in U_1$ let $l$ be the largest index
with $t_l>0$. Then $t$ has a gap in $\{1,\dots,l-1\}$, and this depends only on the types of $t_1,\dots,t_{l-1}$. We sort the
$t\in U_1$ by $l$ and by these types. If $\alpha$ of the types are $1$ and $\beta$ are $2$, this part of $U_1$ has the series
$X^{1+\alpha+2\beta}/(1-X)^{1+\beta}$. Its degree is $\alpha+\beta\le l-3\le n-3$, because a gap has two empty vertices.

For $t\in U_2$ we have $t_1>B$. So $t_1\ge1$, a gap of $t$ begins at some $i\ge2$, and $t_n=0$ because no chip lies beyond this
gap. Moreover $|t|=(t_1-B)+\sum_{k=2}^n(k-1)t_k$. We sort the $t\in U_2$ by the types of $t_2,\dots,t_n$. One part has the series
\[
  \frac X{1-X}\prod_kX^{k-1}\prod_l\frac{X^{2(l-1)}}{1-X^{l-1}},
\]
where $k$ and $l$ run through the indices in $\{2,\dots,n\}$ with type $1$ and with type $2$. Its degree is the sum of $k-1$ over
all $k\ge2$ with $t_k\ne0$. Since $t_i=t_n=0$, it is at most $(1+2+\dots+(n-2))-1=h$. It is $h$ only if $t_2$ and $t_n$ are the only
zeros among $t_2,\dots,t_n$, and then $t_3=\dots=t_{n-1}=1$, because $\{2,\dots,n\}$ has to be a gap. We have $h>n-3$ because
$n\ge4$. So exactly one of the series of the parts has the degree $h$. The others and $1/(1-X)^n$ have a smaller degree. Hence
\eqref{eq:pathseries} has the degree $h$.
\end{proof}

For $n=4$ the claim in the proof gives $R(c)=\binom{c+3}3-3c-2$ for $c\ge3$, but $R(2)=3$, while the formula gives $2$.

\section{Small graphs}\label{sec:small}

From now on let $c_0$ be the smallest number such that $R(c)=q(c)$ for all $c\ge c_0$, and let $p$ be the period of $q$.
Table~\ref{tab:small} shows what a computer search gives for all connected simple graphs with three or four vertices. All numbers
$R(c)$ with $c\le240$ were found by carrying out all moves. They agree with $q(c)$ from $c_0$ on, but not for $c_0-1$. The result
is proved for the triangle, see \eqref{eq:triangle}, and for the path with four vertices and an inner vertex. Apart from this, the
entries for $q$, $c_0$ and $p$ are computed and not proved.

\begin{table}[ht]
\caption{The quasipolynomials for all connected simple graphs with three or four vertices. A list
$[\alpha_0,\dots,\alpha_{k-1}]$ stands for the number $\alpha_i$ with $i\equiv c$ modulo $k$. The paw is a triangle with a pendant
edge, and the diamond is $K_4$ without an edge.}\label{tab:small}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{llccccl}
\toprule
$G$ & $r$ & $\kappa(G)$ & $2E-n$ & $c_0$ & $p$ & $(n-1)!\,\kappa(G)\,q(c)$ \\
\midrule
path & end & 1 & 1 & 1 & 1 & $c^2+3c$ \\
path & middle & 1 & 1 & 1 & 1 & $c^2+3c-2$ \\
triangle & any & 3 & 3 & 1 & 3 & $c^2+3c+[-6,2,2]$ \\
\midrule
star & leaf & 1 & 2 & 2 & 1 & $c^3+6c^2-7c$ \\
star & center & 1 & 2 & 2 & 1 & $c^3+6c^2-7c-12$ \\
path & end & 1 & 2 & 2 & 1 & $c^3+6c^2-c$ \\
path & inner & 1 & 2 & 3 & 1 & $c^3+6c^2-7c-6$ \\
paw & degree 1 & 3 & 4 & 2 & 3 & $c^3+6c^2-3c+[36,-4,28]$ \\
paw & degree 2 & 3 & 4 & 4 & 3 & $c^3+6c^2-[21,9,9]c+[0,2,-14]$ \\
paw & degree 3 & 3 & 4 & 5 & 3 & $c^3+6c^2-21c-[0,40,8]$ \\
cycle & any & 4 & 4 & 3 & 4 & $c^3+6c^2-[10,13]c+[48,6,-12,6]$ \\
diamond & degree 2 & 8 & 6 & 4 & 8 & $c^3+6c^2-[28,31]c+[96,24,-24,60,96,24,120,60]$ \\
diamond & degree 3 & 8 & 6 & 5 & 8 & $c^3+6c^2-[28,13,16,13]c+[48,6,48,-42,-48,-114,48,78]$ \\
$K_4$ & any & 16 & 8 & 5 & 4 & $c^3+6c^2-[88,43,52,43]c+[96,132,168,-48]$ \\
\bottomrule
\end{tabular}
\end{table}

The ancillary file \file{quasipolynomials.json} contains the same data for all $74$ pairs $(G,r)$ where $G$ is a connected simple
graph with $n\le5$, and for all $68$ pairs where $G$ is a tree with six or seven vertices. For these trees we used
Lemma~\ref{lem:obstruction} instead of a search. All $c$ up to $56$ at least were treated, and at least $15$ more values of $R(c)$
were known than are needed to find $q$. In $22$ of the $74$ cases with $n\le5$ we have $c_0>2E-n$.

Two ancillary Python programs without common code check these data and statements of this paper in small cases. The program
\file{verify.py} carries out all moves. The program \file{second\_check.py} decides with the algorithm of \cite[Theorem 11]{HKT} for
every configuration whether its reduced firing vector is legal. The proofs do not use the programs.

\section{Open questions}\label{sec:open}

How large can $c_0$ be, in terms of $n$ and $E$? By Proposition~\ref{prop:path} there is no bound that is linear in $n$ and $E$.

What can be said about the period? By \eqref{eq:chi} the number of debt-reachable configurations is a quasipolynomial in $c$ whose
period divides the exponent of the critical group, see also \cite[Theorem 4.1]{Sch}. The period of $q$ can be larger. In
\cite{Sch} this was noticed for the cycle with five vertices, where it seems to be $10$. The critical group of a tree is trivial,
but for the paths in Proposition~\ref{prop:path} with $n=4,5,6,7$ we find the periods $1,2,6,12$. (By the proof they divide the least
common multiple of $1,2,\dots,n-3$.) In all cases in our file the period of $q$ is a multiple of the exponent of the critical group.
Is this always so?

What do the coefficients of $c^{n-3}$ and of lower powers count? If $G$ is simple, a set $S$ with two elements in
Lemma~\ref{lem:obstruction}(b) consists of two neighbors without chips. So the coefficient of $c^{n-3}$ should depend on the edges of
$G$. The two paths with four vertices in Table~\ref{tab:small} show that it also depends on $r$.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.


\begin{thebibliography}{99}
\raggedright

\bibitem{BL}
A. Bj\"orner and L. Lov\'asz, Chip-firing games on directed graphs, \emph{J. Algebraic Combin.} \textbf{1} (1992),
305-328. \href{https://doi.org/10.1023/A:1022467132614}{doi:10.1023/A:1022467132614}.

\bibitem{ES}
S. Eilenberg and M. P. Sch\"utzenberger, Rational sets in commutative monoids, \emph{J. Algebra} \textbf{13} (1969),
173-191. \href{https://doi.org/10.1016/0021-8693(69)90070-2}{doi:10.1016/0021-8693(69)90070-2}.

\bibitem{GS}
S. Ginsburg and E. H. Spanier, Semigroups, Presburger formulas, and languages, \emph{Pacific J. Math.} \textbf{16} (1966),
285-296. \href{https://doi.org/10.2140/pjm.1966.16.285}{doi:10.2140/pjm.1966.16.285}.

\bibitem{HKT}
B. Hujter, V. Kiss, and L. T\'othm\'er\'esz, On the complexity of the chip-firing reachability problem, \emph{Proc. Amer.
Math. Soc.} \textbf{145} (2017), 3343-3356. Theorems are numbered as in
\href{https://arxiv.org/abs/1507.03209v4}{arXiv:1507.03209v4}.

\bibitem{Ito}
R. Ito, Every semilinear set is a finite union of disjoint linear sets, \emph{J. Comput. System Sci.} \textbf{3} (1969),
221-231. \href{https://doi.org/10.1016/S0022-0000(69)80014-0}{doi:10.1016/S0022-0000(69)80014-0}.

\bibitem{LR}
L. H. Landweber and E. L. Robertson, Properties of conflict-free and persistent Petri nets, \emph{J. ACM} \textbf{25}
(1978), 352-364. \href{https://doi.org/10.1145/322077.322079}{doi:10.1145/322077.322079}.

\bibitem{LO}
B. Lyons and M. Olsen, Self-reachable chip configurations on trees, preprint, 2024.
\href{https://arxiv.org/abs/2409.00763}{arXiv:2409.00763}.

\bibitem{Mayr}
E. W. Mayr, Persistence of vector replacement systems is decidable, \emph{Acta Inform.} \textbf{15} (1981), 309-318.
\href{https://doi.org/10.1007/BF00289268}{doi:10.1007/BF00289268}.

\bibitem{Mue}
H. M\"uller, Decidability of reachability in persistent vector replacement systems, in: \emph{Mathematical Foundations of
Computer Science 1980}, Lecture Notes in Comput. Sci. \textbf{88}, Springer, 1980, 426-438.
\href{https://doi.org/10.1007/BFb0022522}{doi:10.1007/BFb0022522}.

\bibitem{OEIS}
OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences}, \url{https://oeis.org}.

\bibitem{Sch}
J. Schneider, Enumeration and quasipolynomiality of chip-firing configurations, preprint, 2011.
\href{https://arxiv.org/abs/1104.0279}{arXiv:1104.0279}.

\bibitem{Woods}
K. Woods, Presburger arithmetic, rational generating functions, and quasi-polynomials, \emph{J. Symb. Log.} \textbf{80}
(2015), 433-449. Theorems are numbered as in \href{https://arxiv.org/abs/1211.0020v2}{arXiv:1211.0020v2}.

\end{thebibliography}
\end{document}